\documentclass[aip,jmp,reprint,amsmath,amssymb]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,68,93}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Electric flux and continuum observables from signed worldsheets in Wilson QCD},pdfauthor={Luka Buttigan}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\SU}{\mathrm{SU}}

\newcommand{\EE}{\mathbb E}
\newcommand{\one}{\mathbf{1}}

\newcommand{\Prob}{\mathbb P}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\Ree}{\operatorname{Re}}
\newcommand{\Imm}{\operatorname{Im}}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\He}{\operatorname{He}}
\newcommand{\code}[1]{\texttt{#1}}

\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\pf}{\par\noindent\textit{Proof.}\enspace}
\newcommand{\done}{\unskip\nobreak\hfill\(\square\)\par}
\begin{document}
\title{Electric flux and continuum observables\texorpdfstring{\\}{ }from signed worldsheets in Wilson QCD}
\author{Luka Buttigan}
\email{luka.buttigan@outlook.com}
\noaffiliation
\begin{abstract}
A lattice worldsheet can cross a time slice in either orientation.
How much of the electric flux can be inferred from the two crossing counts? For four-dimensional Wilson quantum chromodynamics (QCD) with six flavors,
the counts on one cut have a positive joint law even though the surface
expansion has signs. We give an exact inverse for the probabilities of
electric representations. In a weak-coupling regime we also classify
which observables can be estimated without exponentially large noise.
The estimator uses one count pair and is required to be unbiased
conditional on every electric label. Among fixed observables of polynomial
growth, exactly the polynomials in the two Casimirs on each triality
class admit such an estimator with subexponential second moment.
For a fixed representation projector the exponential rate is one.
We obtain sharp powers for polynomial observables and show why
electric propagation costs exponentially more than its generator.
These finite-lattice results require no continuum existence theorem.
Using an archived construction of massive quantum chromodynamics, we
then transfer the full ordered local correlations to marked surfaces at
fixed physical separations. The resulting data determine the distribution
of distinct vacuum correlation functions and the cyclic real-time theory
in a chosen reconstructed vacuum. Thus a local electric projector can be expensive to estimate even
when all the calibrated surface measurements have a common limit.
\end{abstract}
\maketitle

\section{What can be seen at a cut?}\label{sec:intro}

Consider two strands of color flux, one in the quark representation
and one in the antiquark representation. They can form a color singlet
or a color octet. Count the two strands as they cross a time slice.
In either case we record one forward crossing and one backward crossing. These labels refer to the color field on a link. Quark flavor does
not enter the label. The electric representation cannot be read from
this record alone. A distribution of many such records, however,
contains more information.

This paper asks three questions. Can the distribution of electric
representations be recovered exactly? How sensitive is that recovery
to rare events? And which continuum measurements can we obtain
from the full surface description when we keep the markings of
quark fields and the order of the insertions?

The simplest answer to the second question already illustrates the
problem. Let $\beta$ be the Wilson inverse coupling and let $b_0$ be
the one-plaquette integral in the convention that the weight at the
identity is one. The probability of the trivial electric representation
on a link satisfies
\begin{equation}
  p_0=\ee^\beta b_0\,\Prob(\text{no sheet crosses at that link}).
  \label{eq:first}
\end{equation}
This probability is recovered from just one entry of the count
distribution. As $\beta$ increases, that entry becomes exponentially
rare. We show that using every other count as well cannot improve
the exact, conditionally unbiased readout. By contrast, subtracting the backward count from
the forward count and taking the remainder modulo three gives the
triality of the representation on every sample.

We use the Wilson action\cite{Wilson:1974sk} with six fundamental
Wilson fermions. Invariant tensors and Weingarten functions provide established
methods of group integration.\cite{Creutz:1978ub,Borisenko:2018csw}
Exact spin-foam and surface representations of pure gauge theory
include results at finite numbers of colors.\cite{Oeckl:2000hs,Cao:2023uqm,Lemoine:2026ika}
Loop representations for Wilson fermions in the two-dimensional
Schwinger model and dual expansions with dynamical staggered fermions
give important precedents.\cite{Gattringer:1999hr,Cherrington:2007is,Marchis:2017oqi,Gagliardi:2019cpa}
We take the existence of surface expansions as a starting point.
Our results concern the observation made by a cut, its inverse and
the relation between the marked surfaces and continuum fields.

Sections~\ref{sec:finite}--\ref{sec:rates} concern the lattice.
We always state what the observer may use. A count estimator uses the
two numbers on one temporal plaquette. Its conditional mean must be
right for \emph{each} electric representation, so the same rule works
when the surrounding lattice changes. Our bounds apply to these
estimators. They give no lower bound for algorithms that keep other
information, use biased regularization or exploit a known prior.

Section~\ref{sec:continuum} uses a different set of observations.
The full signed sum admits local source insertions, including ordered
fermion products. We use the archived OpenAI construction of massive QCD
in Ref.~\onlinecite{archive} as the existence input for a continuum
limit. We state where that input is needed. The additional vacuum
argument recovers the distribution of the distinct separated
correlation functions from unprepared measurements. The string description here is a sum of oriented lattice
worldsheets. Their boundaries can carry quark hops and three strands
can meet at a color junction. The equivalence concerns the measurements
generated by those rules. It requires no smooth string background.

\section{The finite system and its surface description}\label{sec:finite}

\subsection{Conventions}

Use a periodic four-dimensional lattice of common even side $n\ge4$.
There are $V=n^4$ sites. Each positive link carries an $\SU(3)$
matrix, integrated with probability Haar measure. Write $U_p$ for the
ordered product around a plaquette $p$. For a single matrix $g$ set $X=\tr g$ and $Y=\tr g^{-1}$.
With $t=\beta/6>0$, write the face weight as
\begin{equation}
 \sigma(g)=1-\Ree X/3,\qquad
 h_\beta(g)=\ee^{-\beta\sigma(g)}=\ee^{-\beta}\ee^{t(X+Y)} .
 \label{eq:h}
\end{equation}
For each flavor $f$ let $L_\mu$ be the gauge-covariant forward shift,
including the antiperiodic sign at the seam in direction $\mu$.
Use Hermitian Euclidean Dirac matrices $\gamma_\mu$ and put
\begin{equation}
 D_f=d_f I-\sum_{\mu=1}^4
 \left(\frac{I-\gamma_\mu}{2}L_\mu+
       \frac{I+\gamma_\mu}{2}L_\mu^\dagger\right),
 \qquad d_f=4+m_f .
 \label{eq:dirac}
\end{equation}
The six $m_f$ are real bare parameters. We integrate
$\prod_p h_\beta(U_p)\exp(-\bar\psi D\psi)$ with
$D=\bigoplus_f D_f$. The Grassmann integral extracts the coefficient
of the ordered product $\prod_j\psi_j\bar\psi_j$. Without a source
this produces $\prod_f\det D_f$. We denote the integrated partition
function by $Z$ and use $\av{\cdot}$ for division by $Z$.

\subsection{A sum with no remaining link variables}

Here are the instructions for evaluating a marked surface. They
also fix the meaning of the counts used below.

\emph{Faces.} Put $r,s\ge0$ labeled copies of a plaquette in the two
orientations. Give the copies weight
\begin{equation}
 w_{rs}=\ee^{-\beta}\frac{t^{r+s}}{r!s!}.
 \label{eq:w}
\end{equation}
Trace the color at the four corners of each copy. A side supplies a
matrix entry or its conjugate, with endpoints exchanged when required
by the direction of transport.

\emph{Boundaries.} At row $i$ of the spin matrix take either a vacancy
of weight one or the ordered pair $\psi_j\bar\psi_i$ with the
corresponding coefficient of $D_{ij}$. A hop adds a side of the
specified orientation. Append all source letters in their given order.
Keep only terms in which each column and bar occurs once. Multiply by
the sign of the permutation into paired order. This prescription is
exact because each $\sum_j D_{ij}\psi_j\bar\psi_i$ is even with square
zero. It works when the matrix is singular.

\emph{Links.} Collect \emph{all} visits to the same link. Replace a
conjugate entry by its signed two-by-two cofactor. For $3j$ forward
entries, partition the positions into unordered triples. For every
triple use an alternating tensor on the row colors and one on the
column colors in the same order. Sum the products over partitions
and multiply by
\begin{equation}
                 \omega_j=\frac{2}{(j+1)!(j+2)!}.
 \label{eq:link}
\end{equation}
Other lengths give zero. In geometric terms a triple is a junction
along which three sides meet. An insertion can contain several
paths and spin letters. There is no restriction to disjoint paths.

For a short verification of \eqref{eq:link}, the matrix of the
partition sum has both ends in the invariant tensors, commutes with
slot permutations and has trace $(3j)!/j!$. By Schur--Weyl duality
the invariant subspace is the irreducible symmetric-group module
of shape $(j,j,j)$.\cite{Fulton:2004uyc}
The hook-length formula gives its dimension
$2(3j)!/[j!(j+1)!(j+2)!]$. Thus the stated multiple is the Haar
projection. The center kills lengths not divisible by three.

At most $(j!)^2$ partitions survive for any specified row colors.
Their absolute weight is at most $(j!)^2\omega_j\le1$.
A reversed entry costs at most a factor two and a face at most
$3^4$ choices of colors. The factorials in \eqref{eq:w} make the
sum absolutely convergent at a fixed regulator, since the boundary
and source lists have finite expansions. We may therefore integrate
the face series term by term. The resulting sum equals the Wilson
integral of the ordered polynomial sources. We use this equality
before taking any limit. The absolute bound just given grows with
the volume and the coupling.

A simple example shows how the surface and link measurements correspond.
For a source $O$ let $\mathcal S[O]$ be the sum just defined, divided
by the unmarked sum. A factor in brackets can also instruct us to
weight a configuration by a function of its face counts. Write
$(r)_k=r(r-1)\cdots(r-k+1)$, with $(r)_0=1$. Then
\begin{equation}
 \mathcal S[(R_p)_k(S_p)_l O]
       =t^{k+l}\av{(\tr U_p)^k(\tr U_p^{-1})^l O}.
 \label{eq:mark}
\end{equation}
Choosing $k$ distinct forward sheets and $l$ distinct reverse sheets
cancels the corresponding factors in the two factorials. Removing
these copies and retaining their perimeters as source loops gives
\eqref{eq:mark}. The remaining copies and the loops still share
every visited link. This identity concerns marked sums even when
different plaquettes or ordered spin sources are present.
A three-quark source instead adds three spin letters with their
colors contracted by $\epsilon$. It consumes three slots in the
same boundary rule. This is why recording unmarked counts alone
would give a smaller set of measurements.

\subsection{Positive counts on one time slice}\label{sec:positive}

Slice the lattice between two successive times. It intersects one
temporal plaquette for each spatial link $e$. Denote the two numbers
of copies there by $R_e,S_e$. An electric label
$\lambda=(a,b)$ denotes the irreducible representation of $\SU(3)$
with Dynkin indices $a,b\ge0$, dimension
$d_\lambda=(a+1)(b+1)(a+b+2)/2$ and character $\chi_\lambda$.
The orientation convention is fixed by the kernel
$\chi_\lambda(W V^\dagger)$ from spatial configuration $V$ to $W$.
Changing the convention exchanges $a,b$.

The character of $r$ fundamental and $s$ conjugate factors is
$X^rY^s$. Write $m_{rs,\lambda}$ for the multiplicity of
$\chi_\lambda$ in it. The electric multiplier and a probability kernel
are
\begin{equation}
 d_\lambda b_\lambda=\int h_\beta\overline{\chi_\lambda}\dd g
                 =\sum_{r,s}w_{rs}m_{rs,\lambda},\qquad
 K_\lambda(r,s)=\frac{w_{rs}m_{rs,\lambda}}{d_\lambda b_\lambda}.
 \label{eq:channel}
\end{equation}
The highest weight occurs at $(r,s)=(a,b)$, so $b_\lambda>0$.

\begin{theorem}[One-cut law]\label{th:cut}
For real $d_f$, the partition function is strictly positive.
After summing everything else, the counts on one time cut have the
joint probability law
\begin{equation}
 \Prob\big((R_e,S_e)=(r_e,s_e)\ \text{for all }e\big)
       =\sum_{\boldsymbol\lambda}p(\boldsymbol\lambda)
                      \prod_e K_{\lambda_e}(r_e,s_e).
 \label{eq:joint}
\end{equation}
Here $p$ is the joint probability of the commuting electric projections
on the cut. The counts are independent conditional on the labels.
The labels themselves can be correlated. Every single-link label has
positive probability.
\end{theorem}

\pf
Use the transfer factorization in Appendix~\ref{app:transfer}.
In the notation there the time propagation is $B$ and the spatial
and spin multiplication is $A$. The self-adjoint operator
$T=B^{1/2}AB^{1/2}$ satisfies $Z=\Tr(T^n)>0$.
Let $P_{\boldsymbol\lambda}$ be the product of the link
representation projections, with the time-spin indices untouched.
These projections commute with $B$. Fixing the counts at this cut
changes the multiplier $b_{\lambda_e}$ to
$b_{\lambda_e}K_{\lambda_e}(r_e,s_e)$. Inserting this diagonal
multiplier between the two square roots of $B$ gives \eqref{eq:joint}
with $p(\boldsymbol\lambda)=\Tr(T^n P_{\boldsymbol\lambda})/Z$.
Even $n$ gives nonnegativity and the projections sum strongly to the
identity. Trace-class continuity gives normalization.

To see strict positivity for a given single-link label, take the
trace of a simple spatial loop through the link in that representation,
with its orientation chosen to match the projection. Tensor this
function with the fully occupied exterior index. The vector is
invariant and belongs to a positive eigenspace of $B$ because all
multipliers in \eqref{eq:channel} are positive. Its expectation of
$A$ is strictly positive by the unit diagonal entry in
\eqref{eq:slice}. Its expectation of $T$ is therefore positive,
and so is that of $T^n$ by the even power. This proves the claim.\done

This argument concerns one cut after the other variables have been
summed. It does not give a positive joint process at different times.
The distinction is important because the spatial factor usually mixes
electric representations.

\subsection{The transfer operator in strand coordinates}\label{sec:cutspace}

There is an operator reason why the two counts keep some information
and lose some. It also gives a way to define the transfer on a countable
space of strand configurations.

Expand each trace in the time convolution $B_0(V,W)$ of
Appendix~\ref{app:transfer} as a sum over two endpoint colors.
A forward copy contributes $\overline{V_{ij}}W_{ij}$ and a backward
copy its conjugate. Let $\alpha$ record the ordered colors and
orientations on the cut, $w_\alpha$ the product of \eqref{eq:w}, and
$p_\alpha(V)$ the product of all the $V$ factors. For a time-spin
index $I$ define
\begin{equation}
       L|\alpha,I\rangle=\sqrt{w_\alpha}\,
                    \Pi(p_\alpha\otimes e_I),\qquad
       T_{\rm surf}=L^\dagger A L .
 \label{eq:surfaceoperator}
\end{equation}
Each entry of $T_{\rm surf}$ can be evaluated by the same link rule.
There is one spatial layer, a finite exterior contraction, and the
vertex averages from $\Pi$. The vertex averages involve only matrix
entries and their conjugates and so also use \eqref{eq:link}.

The diagonal sum of the scalar kernel is finite and $LL^\dagger=B$.
In the polar decomposition $L=B^{1/2}J$, $J$ is unitary from the
orthogonal complement of $\ker L$ onto the invariant space, since
all electric multipliers are positive. Thus $T_{\rm surf}=J^\dagger T J$
after the null space is removed. If $E_{rs}$ selects a count pair
on one link in the strand basis, then on the invariant space
\begin{equation}
                J E_{rs}J^\dagger
                    =\sum_\lambda K_\lambda(r,s)P_\lambda .
 \label{eq:povm}
\end{equation}
Indeed, sandwich both sides by $B^{1/2}$ and use the selected face
expansion. The range of $B^{1/2}$ is dense on the invariant space, which proves
the identity without a bounded inverse for $B$. The operators in
\eqref{eq:povm} are positive and sum to the identity, but are generally
not projections. A single observed count can be compatible with
several different electric labels.
\section{Reading electric representations from the counts}\label{sec:inverse}

\subsection{An exact inverse}

Write $R,S$ for the two counts on the chosen temporal plaquette.
The estimator for a function $f$ of the representation may depend
on the coupling. We call $G_\beta$ \emph{conditionally unbiased} if
\begin{equation}
     \sum_{r,s\ge0} K_\lambda(r,s)G_\beta(r,s)=f(\lambda)
                   \quad\text{for every }\lambda.
 \label{eq:unbiased}
\end{equation}
Knowing the answer for a single background is much weaker. A constant
equal to that answer would pass such a test.

To recover the probability of a given label $\lambda=(a,b)$,
expand its character as a polynomial,
$\chi_\lambda=\sum c^\lambda_{rs} X^rY^s$. Then the estimator for
$f(\mu)=\one_{\mu=\lambda}$ is
\begin{equation}
               G_{\lambda,\beta}(r,s)=
                 \frac{d_\lambda b_\lambda}{w_{rs}}c^\lambda_{rs}.
 \label{eq:inverse}
\end{equation}
Indeed, decomposing each monomial back into characters gives
$\sum c^\lambda_{rs}m_{rs,\mu}=\one_{\mu=\lambda}$.
Only $r+s\le a+b$ are needed. This follows, for example, from
the character formula
\begin{align}
 \chi_{a,b}(X,Y)&=h_a(X,Y)h_b(Y,X)-h_{a-1}(X,Y)h_{b-1}(Y,X),\nonumber\\
 \sum_{k\ge0}h_k(X,Y) z^k&=(1-Xz+Yz^2-z^3)^{-1}
 \label{eq:schur}
\end{align}
with $h_{-1}=0$. The $h_k$ are characters of symmetric powers.
Contracting one upper and one lower index gives the subtracted
trace part in \eqref{eq:schur}.\cite{Fulton:2004uyc}
The only term of degree $a+b$ is $X^aY^b$.

The character of the trivial representation is one, giving
\eqref{eq:first}. The octet has character $XY-1$. Its estimator
therefore subtracts a multiple of the zero-count event from a multiple
of the $(1,1)$ event. A negative coefficient is essential, even though
the input and output distributions are positive. Multiplying
\eqref{eq:inverse} over any set of links on the cut recovers their
joint projection probability by conditional independence.

The same inverse can be used in ordered experiments. Insert a
factor \eqref{eq:inverse} at each of several distinct time cuts.
If $d_j>0$ are the cyclic gaps in lattice steps and $\sum d_j=n$,
the resulting normalized signed sum is
\[
           \Tr(P_{\lambda_1}T^{d_1}\cdots P_{\lambda_k}T^{d_k})/Z .
\]
This follows by applying \eqref{eq:povm} separately at each cut.
It is an ordered correlation. The one-cut probability interpretation
requires no assertion about the sign of this expression.

\begin{figure}[tb]
\centering
\includegraphics[width=.94\linewidth]{counts.pdf}
\caption{A cut through two oppositely oriented copies of a plaquette
and the supports of two count laws. In the displayed range, every
filled point is possible in both the singlet and octet. The open point
occurs only in the singlet of these two representations. The count $(1,1)$
therefore has to be interpreted together with other outcomes.}
\label{fig:counts}
\end{figure}

\subsection{What can be read without subtraction?}

The center acts on $\lambda=(a,b)$ by its charge
$\tau(\lambda)=a-b\bmod 3$, called triality. The conditional law
vanishes unless $r-s\equiv\tau(\lambda)\bmod 3$. Conversely any
two representations with the same triality share a count event.
Take only forward copies. A Young diagram for $(a,b)$ has rows
$(a+b,b,0)$. Adding full columns of height three leaves the
$\SU(3)$ representation unchanged. Thus every sufficiently large
forward count in the same congruence class contains both labels.

It follows that the quantities which can be assigned exactly to
\emph{each sample} are precisely the functions of triality. Even
allowing a randomized rule with nonnegative probabilities cannot
recover all labels. A point mass in the input label would have to
give the same point mass in the output, forcing distinct answers on
a shared event. Figure~\ref{fig:counts} shows the simplest conflict.

\subsection{The distribution in the interacting system}

We will bound the size of \eqref{eq:inverse} under the actual count law,
denoted by $P_\beta$. Dependence on volume and masses is implicit.
A useful reference law $\pi_\beta$ consists of independent Poisson
variables of mean $\beta/2$ each,
\begin{equation}
        \pi_\beta(r,s)=w_{rs}3^{r+s}.
\end{equation}
It would arise from the label distribution $d_\lambda^2 b_\lambda$,
since the dimension of $X^rY^s$ as a tensor product is $3^{r+s}$.
There is no assumption that the interacting electric labels follow
this reference distribution.

For the estimates as $\beta\to\infty$ we make the following hypotheses.
The six diagonal entries satisfy $3<d_f\le5$. The lattice side is an
even multiple of some fixed integer $L\ge2$ and
$\log(1+\beta)=O(n)$. Constants may depend on $L$ and the constant
in the last bound. Section~\ref{sec:continuum} verifies these
conditions eventually for a particular massive-QCD sequence.

\begin{proposition}[Comparison of count laws]\label{prop:comparison}
Under these hypotheses there are constants $c,C>0$ such that, for
all sufficiently large $\beta$ and all $r,s$,
\begin{equation}
 \frac{c}{(1+r+s)^4}\pi_\beta(r,s)
 \le P_\beta(r,s)\le C\pi_\beta(r,s).
 \label{eq:compare}
\end{equation}
In addition, $\|P_\beta-\pi_\beta\|_{\tv}=O(\beta^{-1/2})$.
\end{proposition}

Total variation controls the error in the probability of an event.
A small absolute error can still overwhelm a rare event such as
$(R,S)=(0,0)$. We need the pointwise comparison as well.

\pf
Use an axis perpendicular to the plaquette as time, so that the
plaquette is contained in a spatial layer. Appendices~\ref{app:transfer}
and~\ref{app:estimate} prove that its marginal $\rho_\beta$ is a
probability measure and, for some $\epsilon>0$,
\begin{equation}
            \int \exp\big((1+\epsilon)\beta\sigma(g)\big)
                                \dd\rho_\beta(g)\le C .
 \label{eq:price}
\end{equation}
The extra $\epsilon$ matters. We must remove the entire weight of
the measured face. Write
\[
  D_\beta(F)=\int F(g)\exp\big(\beta\sigma(g)\big)\dd\rho_\beta(g),
       \qquad 1\le D_\beta(1)\le C .
\]
This is the expectation with the weight of the plaquette deleted,
still divided by the original partition function. For a fixed smooth
class function $F$ we have
$D_\beta(F)=F(1)D_\beta(1)+O_F(\beta^{-1})$. Indeed the first derivative
at the identity vanishes by conjugation invariance, and
$\|g-I\|_{\rm HS}^2=6\sigma(g)$. The estimate follows from
\eqref{eq:price}. Replacing the face by a Taylor term or a character
term gives respectively
\begin{align}
 \frac{P_\beta(r,s)}{\pi_\beta(r,s)}
     &=D_\beta\big((X/3)^r(Y/3)^s\big),\label{eq:countdensity}\\
 p_\lambda&= d_\lambda b_\lambda D_\beta(\chi_\lambda).
 \label{eq:labeldensity}
\end{align}
The first identity gives the upper bound. In the second,
$D_\beta(\chi_\lambda)$ is bounded below for any fixed label once
$\beta$ is large.

For the lower bound choose the trivial, fundamental or conjugate
fundamental label $\mu$ of the required triality. With $N=r+s$,
\begin{equation}
              m_{rs,\mu}\ge c\,3^N(1+N)^{-4}.
 \label{eq:multlow}
\end{equation}
To verify this, integrate $(X/3)^r(Y/3)^s\overline{\chi_\mu}$.
Only the three central elements attain $|X|=3$. Their neighborhoods
contribute equally by triality. In exponential coordinates $g=\exp(\ii H)$
near the identity with $H$ traceless Hermitian,
\[
           \log(X/3)=-\tr H^2/6+O(\|H\|^3).
\]
Setting $H=K/\sqrt N$ gives the same positive leading Gaussian integral
for every $r,s$ with total $N$. The error in the exponent on bounded
$K$ is $O(\|K\|^3/\sqrt N)$ uniformly. The modulus admits a fixed
Gaussian majorant and the complement of the neighborhoods contributes
exponentially little. Eight real coordinates give $N^{-4}$.
At bounded $N$, pair opposite factors, take singlets from triples and
use a remaining pair of identical factors in the alternating channel.
This proves positivity for all the remaining cases. Retaining $\mu$
alone in \eqref{eq:joint} and using \eqref{eq:labeldensity} now gives
the lower bound.

To prove total variation convergence set $\delta=\sigma(g)$. Near
the identity $\Imm(X/3)=O(\delta^{3/2})$, by the missing linear trace
term. Thus $\log(X/3)=-\delta+O(\delta^{3/2})$ and similarly for $Y$.
For $N\le2\beta$ the logarithm of the integrand in
\eqref{eq:countdensity}, including the deleted weight, has modulus at
most $|N-\beta|\delta+C\beta\delta^{3/2}$ in this neighborhood.
Its real part is at most $\beta\delta$ since $|X|\le3$.
Use $|\ee^z-1|\le |z|\max(1,\ee^{\Ree z})$ and \eqref{eq:price}.
Outside the neighborhood the contribution is exponentially small.
We obtain
\begin{equation}
 \left|P_\beta(r,s)/\pi_\beta(r,s)-1\right|
       \le C\big(|N-\beta|/\beta+\beta^{-1/2}\big)
                         \quad(N\le2\beta).
 \label{eq:near}
\end{equation}
Under $\pi_\beta$, $N$ is Poisson with mean $\beta$.
Its mean absolute deviation is at most $\sqrt\beta$ and its upper
tail beyond $2\beta$ is exponentially small. The global upper bound
handles this tail and proves the assertion.\done
\section{Which electric measurements are stable?}\label{sec:rates}

Two functions of the label will appear repeatedly. Set
\[
  \ell=\left((2a+b)/3+1,\ (b-a)/3,\ -(a+2b)/3-1\right),\qquad
  C_2=\sum_i\ell_i^2-2,\qquad C_3=\sum_i\ell_i^3 .
\]
These are the quadratic and cubic Casimirs in our normalization.
The group metric is $-\tr(AB)$ on the Lie algebra, so the positive
Laplacian has eigenvalue $C_2$. The quadratic Casimir measures the
size of a representation. The cubic one reverses sign under conjugation.
Together they determine the ordered triple $\ell$ and hence the label.
The next theorem distinguishes measuring these two quantities from
isolating a single value of the pair.

\begin{theorem}[Classification and cost]\label{th:main}
Assume the lattice conditions of Proposition~\ref{prop:comparison}.
Let $f$ be a fixed nonzero complex function on the labels, bounded
by a polynomial in $1+a+b$. There is a unique conditionally unbiased
function of one count pair with finite second moment. Denote it by
$G_\beta$ and set $M_\beta=\EE_{P_\beta}|G_\beta|^2$.
\begin{enumerate}
\item The condition $\liminf_{\beta\to\infty}\beta^{-1}\log M_\beta\le0$
holds exactly when $f$ agrees, on each triality class, with a polynomial
in $C_2,C_3$. In particular, among bounded functions only functions
of triality have subexponential cost.
\item Write these polynomials as
$f=\sum_{i,j}c_{ij,\tau} C_2^i C_3^j$ and let $D$ be the largest
$3i+5j$ of a nonzero coefficient over all three classes. Then
\begin{equation}
 \lim_{\beta\to\infty}\frac{M_\beta}{\beta^D}
  =\frac13\sum_{\tau=0}^2\ \sum_{3i+5j=D}
              |c_{ij,\tau}|^2 (4/9)^{i+j}\,i!\,j! .
 \label{eq:leading}
\end{equation}
\item For the indicator of any single representation,
$\lim_{\beta\to\infty}\beta^{-1}\log M_\beta=1$.
This last assertion also holds for labels depending on $\beta$
if $a+b=o(\beta)$.
\end{enumerate}
\end{theorem}

For example, the quadratic and cubic estimators have second moments
asymptotic to $4\beta^3/9$ and $4\beta^5/9$. The singlet estimator in
\eqref{eq:first} instead has a cost exponential in $\beta$.
Here cost refers to the second moment of the specified statistic.
This is meaningful even if exact independent samples from the one-cut
law are available for free.

\subsection{Existence and uniqueness}

Given a possible estimator form an entire function of two independent
complex variables,
\begin{equation}
       F_\beta(X,Y)=\sum_{r,s}w_{rs}G_\beta(r,s)X^rY^s .
 \label{eq:generating}
\end{equation}
To verify convergence apply Cauchy--Schwarz with $P_\beta$ and the
lower bound in \eqref{eq:compare}. The remaining series is bounded
on compact sets by a product of exponential series with a polynomial
factor. On $\SU(3)$ the coefficient of $\chi_\lambda$ in
\eqref{eq:generating} must be $f(\lambda)d_\lambda b_\lambda$ by
\eqref{eq:unbiased}. This determines the restriction of $F_\beta$
to the group by completeness of the characters. The possible traces
contain an open set in the complex plane. An entire function vanishing
at $(X,\bar X)$ for all $X$ in that set is zero. Indeed use
$X=u+\ii v$, $Y=u-\ii v$ and apply one-variable uniqueness on a real
rectangle, one coordinate at a time. Thus the power series, and hence
the estimator, are unique.

Conversely, construct $F_\beta$ by the series
\begin{equation}
       F_\beta(X,Y)=\sum_\lambda f(\lambda)d_\lambda b_\lambda
                                  \chi_\lambda(X,Y) .
 \label{eq:character}
\end{equation}
The sum of absolute coefficients of $\chi_{a,b}$ is at most
$2\cdot 3^{a+b}$ by \eqref{eq:schur}. At tensor degree $k$, all
labels have $a+b\le k$ and the sum of multiplicities is at most $3^k$.
Using \eqref{eq:channel}, the sum of absolute coefficients from this
degree is bounded by
$C\ee^{-\beta}(1+k)^q(3\beta)^k/k!$ for a fixed growth exponent $q$.
This proves entire convergence. To estimate a coefficient at
$N=r+s$ sum over $k\ge N$ and divide by $w_{rs}$. The inequalities
$(N+j)!\ge N!j!$ and $r!s!\le N!$ give
\[
  |G_\beta(r,s)|\le C_\beta (1+N)^q18^N .
\]
It has finite second moment by \eqref{eq:compare}, and the same
bound justifies recovery of every character coefficient. In particular
there is no freedom to add a function of the counts with zero mean
in every sector.

\subsection{Why the center controls the cost}

The key step is to turn a statistical bound into a statement about
where a distribution can be supported. Define a central distribution
on the group by
\begin{equation}
              \mathcal T_f=\sum_\lambda d_\lambda f(\lambda)\chi_\lambda .
 \label{eq:distribution}
\end{equation}
This series is understood on smooth tests. Repeated integration by parts
with the group Laplacian gives arbitrarily fast decay of the character
coefficients of a smooth test, since its eigenvalues grow quadratically.
This dominates the polynomial growth of the dimensions and of $f$.

The probability measures $h_\beta\dd g/b_0$ concentrate at the identity.
In fact $b_0\asymp\beta^{-4}$ by the positive quadratic minimum of
$\sigma$ in dimension eight. Hence $0<b_\lambda/b_0\le1$ and
$b_\lambda/b_0\to1$ at every fixed label. Equation~\eqref{eq:character}
then gives $F_\beta/b_0\to\mathcal T_f$ as distributions on the group.

On the other hand, Cauchy--Schwarz in \eqref{eq:generating} bounds
$|F_\beta|^2$ by $M_\beta$ times
\[
 C\sum_{r,s}(1+r+s)^4 w_{rs}(|X|^2/3)^{r+s}
       \le C'(1+\beta)^4
             \exp\big[-\beta(1-|X|^2/9)\big]
\]
on the group. The sum is a Poisson moment. If the second moment grew
more slowly than the inverse of this exponential on a neighborhood,
then $F_\beta/b_0$ would tend uniformly to zero there along a subsequence.
It follows that
\begin{equation}
   \liminf_{\beta\to\infty}\frac{\log M_\beta}{\beta}
      \ \ge\ \sup_{g\in\supp\mathcal T_f}
                  \left(1-\frac{|\tr g|^2}{9}\right).
 \label{eq:support}
\end{equation}
The right side vanishes only if $\mathcal T_f$ is supported on the
three central elements. This is the reason for the appearance of
triality in a question about measurement noise.

\subsection{Distributions at the three central elements}

A distribution supported on finitely many points is a finite sum of
derivatives of point masses.\cite{H_rmander_2003} To recover $f(\lambda)$
pair it with $\overline{\chi_\lambda}/d_\lambda$.
At a central element $\omega I$ the derivatives in translated coordinates
acquire the common factor $\omega^{-\tau(\lambda)}$.
At the identity each derivative is polynomial in $C_2,C_3$.
We give details of the latter assertion to fix the exact algebra in
Theorem~\ref{th:main}.

On a traceless diagonal $H$ with eigenvalues $y_j$ the Weyl formula
expresses the normalized character of $\exp(\ii H)$ as the quotient
\begin{equation}
 \frac{\det(\ee^{\ii\ell_i y_j})/\Delta(\ell)}
      {\det(\ee^{\ii\rho_i y_j})/\Delta(\rho)},
       \qquad \rho=(1,0,-1),
 \label{eq:weyl}
\end{equation}
where $\Delta$ is the Vandermonde. In every homogeneous degree the
numerator determinant is alternating in the $\ell_i$ and in the $y_j$.
Divide both numerator and denominator by $\Delta(y)$. The denominator
has nonzero constant term, as seen from the powers $0,1,2$ of the
exponential series. All coefficients are now symmetric polynomials
in $\ell$. Since $\sum_i\ell_i=0$, the second and third power sums
generate them. Complex conjugation just reverses the signs of the $y_j$.
The full homogeneous Taylor polynomials on traceless Hermitian matrices
are conjugation invariant and determined by restriction to the diagonal.
At each degree this restriction is an injective linear map between fixed
finite-dimensional spaces, so its inverse on the image preserves the
polynomial dependence on the label.

This proves necessity. A polynomial in the Casimirs that stays bounded
on one triality class is constant there. Indeed its composition with
$(a,b)$ is a polynomial bounded on a translated grid with step three in
each coordinate. It is constant first on each row and then on the grid.
The Casimirs are algebraically independent, by the symmetric polynomial
description on the trace-zero plane, so the polynomial expression is
unique on each class.

\subsection{An explicit inverse for polynomial observables}

The inverse can be calculated without any representation sum.
On the diagonal torus with $z_1 z_2 z_3=1$ put
$E_i=z_i\partial_{z_i}-\sum_j z_j\partial_{z_j}/3$.
These are tangential derivatives. With $\Delta(z)$ the Vandermonde,
define, for $k=2,3$,
\begin{equation}
 \mathcal D_k P=\Delta(z)^{-1}
                  \sum_i E_i^k(\Delta(z)P)
                          -\left(\sum_i\rho_i^k\right)P .
 \label{eq:radial}
\end{equation}
The alternant formula gives $\mathcal D_k\chi_\lambda=C_k(\lambda)
\chi_\lambda$. In the independent trace variables $X,Y$, this is a
differential operator of order at most $k$ with polynomial coefficients.
Indeed it has that order off the coincident-root locus and preserves
the polynomial ring by its character action. Applying it to successively
higher monomials through degree $k$ determines the coefficients by
triangular subtraction, so no pole remains.

For a polynomial $P(C_2,C_3)$ calculate
\[
      A_\beta(X,Y)=h_\beta^{-1}
                         P(\mathcal D_2,\mathcal D_3) h_\beta .
\]
Here the operators act on the weight, and the result is a polynomial
in $X,Y,t$. Formula~\eqref{eq:character} follows by applying them to
the exponential series. To turn $A_\beta$ into an estimator replace
each monomial $X^iY^j$ by
\begin{equation}
         \frac{(R)_i(S)_j}{t^{i+j}},
       \qquad (R)_i=R(R-1)\cdots(R-i+1).
 \label{eq:falling}
\end{equation}
This follows by multiplying the two exponential series in
\eqref{eq:generating}. For three different polynomials, choose the
one given by the observed $R-S$ modulo three. This is valid because
triality is exact on each conditional support.

For example, set $N=R+S$ and $Q=R-S$. Direct substitution gives
\begin{equation}
        G_{C_2,\beta}=N^2/2+(2-2t)N+Q^2/6-6t^2 .
 \label{eq:c2}
\end{equation}
The two large terms of order $\beta^2$ cancel near the typical count.
The leading fluctuation comes from the total $N$. The cubic estimator
instead starts with a fluctuation of the orientation $Q$.

\subsection{Exact powers of the noise}

We now calculate these fluctuations for every polynomial.
Conjugating $\mathcal D_k$ by $h_\beta$ replaces each trace derivative
by that derivative plus $t$. The coefficient of $t^k$ is
$\sum_i[E_i(X+Y)]^k$. Use
$E_i(X+Y)=z_i-z_i^{-1}-(X-Y)/3$. For $k=2,3$ the coefficients are
\begin{align}
 A_2&=\tfrac23(X^2+XY+Y^2)-2(X+Y)-6,\nonumber\\
 A_3&=(X-Y)\big[XY+2(X+Y)+3+\tfrac29(X-Y)^2\big].
 \label{eq:symbols}
\end{align}
At $X=Y=3$ both vanish. Their gradients there are $(4,4)$ and
$(24,-24)$. This first-order vanishing fixes the powers in
\eqref{eq:leading}.

Introduce formal variables $\xi,\eta$ by
$X=3+\sqrt{3/t}\,\xi$, $Y=3+\sqrt{3/t}\,\eta$.
In these coordinates the two conjugated operators, divided by
$\beta^{3/2}$ and $\beta^{5/2}$ respectively, converge coefficientwise
on every fixed polynomial space to multiplication by
\begin{equation}
             \frac23\frac{\xi+\eta}{\sqrt2},\qquad
             \frac23\frac{\xi-\eta}{\sqrt2}.
 \label{eq:scaled}
\end{equation}
Here is why terms with derivatives do not contribute at the same order.
A term of order below $k$ is $O(t^{k-1})$. In a term of order $k$,
replacing one $t$ by a derivative costs $t^{-1/2}$.
The coefficient of the possible term of order $t^{k-1/2}$ with
one derivative is a first partial derivative of the principal symbol
in its momentum argument at $(1,1)$. It vanishes there because
each principal coefficient is a sum of products of $k$ factors
$E_i X$ or $E_i Y$, all zero at $z_i=1$. These coefficients are
polynomials in $X,Y$ and hence are $O(t^{-1/2})$ after scaling.
The surviving multiplication term is exactly the first derivative
of \eqref{eq:symbols} in the trace variables. Degrees stay bounded
under a fixed number of operations, so the two limits also apply to
their products.

The last step is to interpret \eqref{eq:scaled} on actual counts.
Let $\mu=3t=\beta/2$. Under the substitution \eqref{eq:falling}, the
images of $1,\xi,\xi^2,\ldots$ have exponential generating function
\[
        \exp(-\sqrt\mu\, z)(1+z/\sqrt\mu)^R .
\]
Writing $R=\mu+\sqrt\mu\,u$ and expanding the logarithm shows
coefficientwise convergence, as polynomials in $u$, to the
coefficients of $\exp(uz-z^2/2)$. These are the probabilists'
Hermite polynomials divided by their factorials. The same holds for
$S$. Orthogonal changes to the sum and difference commute with this
rule by the two-variable generating function.

Under $\pi_\beta$ the two standardized counts converge in law and
moments to independent standard normal variables. Their triality
converges jointly to an independent uniform variable on three values.
For the latter claim insert either nontrivial cube root of unity to
the power $R-S$ into the joint characteristic function. The Poisson
formula gives exponential decay, also after any fixed number of
derivatives at zero. Proposition~\ref{prop:comparison} transfers the
joint limit to $P_\beta$ by total variation and uniform integrability
of every fixed power, using the pointwise upper bound.

Thus $\beta^{-D/2}G_\beta$ converges in law and moments to
\[
 \sum_{3i+5j=D} c_{ij,H}(2/3)^{i+j}
                   \He_i(U)\He_j(W),
\]
where $U,W$ are independent standard normals and $H$ is independent
uniform triality. Hermite orthogonality gives \eqref{eq:leading},
including the case of ties in weighted degree. This proves the
polynomial assertions of Theorem~\ref{th:main}. When $D>0$ each
surviving Hermite term has mean zero. The same leading constant
therefore holds for the variance.

\subsection{The cost of resolving one label}

The character inverse makes the exponential cost quantitative.
For the reference Poisson law one has the exact equality
\begin{equation}
 \frac{\EE_{\pi_\beta}|G_{\lambda,\beta}|^2}{(d_\lambda b_\lambda)^2}
     =\ee^\beta \sum_{r,s}|c^\lambda_{rs}|^2 r!s!
                                  (18/\beta)^{r+s} .
 \label{eq:exactcost}
\end{equation}
It follows by substituting \eqref{eq:inverse}. The physical
second moment has the extra factor $P_\beta(r,s)/\pi_\beta(r,s)$
in each term. At fixed $r,s$ this factor is
$D_\beta(1)+O_{r,s}(\beta^{-1})$ by \eqref{eq:countdensity}.
It cannot suppress the leading term.

Let $k_\lambda$ be the least total degree in $\chi_\lambda$.
For fixed $\lambda$, $b_\lambda/b_0\to1$ and $b_0\asymp\beta^{-4}$.
We obtain
\begin{equation}
 \EE_{P_\beta}|G_{\lambda,\beta}|^2
       \asymp_\lambda \ee^\beta\beta^{-8-k_\lambda}.
 \label{eq:fixedcost}
\end{equation}
Table~\ref{tab:examples} displays the different powers. For example,
in the reference law the singlet probability is $b_0$ and the relative
variance of its estimator is exactly $\ee^\beta-1$. Averaging $m$
independent samples divides this variance by $m$. In the interacting
system the relative variance is $\ee^\beta/D_\beta(1)-1$.
This shows the cost of the empty-face event directly.

\begin{table}[tb]
\caption{Exact factors from \eqref{eq:exactcost}. The last column is
the reference second moment divided by $(d_\lambda b_\lambda)^2\ee^\beta$,
with $v=18/\beta$.}
\label{tab:examples}
\begin{ruledtabular}
\begin{tabular}{lccl}
Label & Character & $k_\lambda$ & Factor\\
\hline
$(0,0)$ & $1$ & 0 & $1$\\
$(1,0)$ & $X$ & 1 & $v$\\
$(1,1)$ & $XY-1$ & 0 & $1+v^2$\\
$(2,2)$ & $X^2Y^2-X^3-Y^3$ & 3 & $12v^3+4v^4$
\end{tabular}
\end{ruledtabular}
\end{table}

The least degree is zero for $a\equiv b\equiv0$ or $a\equiv b\equiv1$
modulo three, three for $a\equiv b\equiv2$, and one otherwise.
To check this, expand \eqref{eq:schur} using
\[
 \sum h_n z^n=\sum_{j\ge0}\frac{(Xz-Yz^2)^j}{(1-z^3)^{j+1}} .
\]
The constant part of $h_{3u}$ is one, and the linear parts of
$h_{3u+1},h_{3u+2}$ are $(u+1)X,-(u+1)Y$. These give the asserted
constants or nonzero linear terms unless $a=3u+2,b=3v+2$.
In that case the quadratic terms in \eqref{eq:schur} cancel.
The quadratic parts of $h_{3u+1},h_{3u+2}$ are
$\binom{u+1}{2}Y^2,\binom{u+2}{2}X^2$. The remaining cubic in the
character is $-(u+1)(v+1)(u+v+2)(X^3+Y^3)/2$.

Finally put $l=a+b=o(\beta)$. Positivity of character multiplicities
in $h_{\beta-l} h_l$ gives, for $l>0$,
\[
 d_\lambda b_\lambda(\beta)\ge b_0(\beta-l)\ee^{-l}
                                     (l/6)^l/(a!b!).
\]
Its logarithm is bounded below by $-o(\beta)$ since $a!b!\le l^l$.
The upper bound $d_\lambda b_0$ is polynomial. The sum in
\eqref{eq:exactcost} is at most $\exp(o(\beta))$ by the degree
and coefficient bounds after \eqref{eq:character}, since
$r!s!(18/\beta)^{r+s}\le1$ eventually for $r+s\le l$.
Its $(a,b)$ term is at least $\exp(-o(\beta))$ by
$a!b!\ge(l/(2\ee))^l$ and $l\log(\beta/l)=o(\beta)$.
Equation~\eqref{eq:compare} changes neither exponent.
This completes the proof of Theorem~\ref{th:main}.

\subsection{Measuring the generator and measuring propagation}\label{sec:propagation}

The preceding theorem has a physical consequence that is easy to miss.
The quadratic Casimir generates electric heat evolution. Its estimator
has polynomial cost. Does the same hold for a finite amount of that
evolution? Even a bounded heat multiplier has exponential cost.
The following result includes the actual powers of the Wilson electric
factor, so that a limiting argument at fixed label alone will not suffice.

Put $r_\lambda=b_\lambda/b_0$. With the metric $-\tr(AB)$ on the Lie
algebra of anti-Hermitian matrices, let $H_s$ be the heat kernel of
$\SU(3)$ at time $s>0$ with respect to probability Haar measure. Its
multipliers are $\exp(-s C_2(\lambda))$. Write
$g_*=\operatorname{diag}(1,\omega,\bar\omega)$ with $\omega=\exp(2\pi\ii/3)$.
This matrix has trace zero.

\begin{proposition}[Electric propagation]\label{prop:heat}
Let $j_\beta$ be positive integers with $j_\beta/\beta\to\tau$,
$0<\tau\le\infty$. For the estimator of
$f_\beta(\lambda)=r_\lambda^{j_\beta}$ one has
\begin{equation}
   \lim_{\beta\to\infty}
   \frac{\EE_{P_\beta}|G_\beta|^2}
        {\ee^\beta b_0^2 D_\beta(1)}
       = H_{3\tau/2}(g_*)^2 ,
 \label{eq:heatrate}
\end{equation}
where $H_\infty=1$. The same limit holds for the fixed function
$f(\lambda)=\exp(-3\tau C_2(\lambda)/2)$ at $0<\tau<\infty$.
\end{proposition}

The right side is strictly positive by positivity of the heat kernel
on a connected compact group. The result concerns the normalized
electric convolution alone. The interacting transfer also includes
a spatial and a spin factor, and they generally do not commute with
the electric projections.

\pf
For a series $A=\sum A_{rs}X^rY^s$ use the weighted coefficient norm
\[
   \|A\|_{\beta,*}=\sum_{r,s}|A_{rs}|(r!s!)^{1/2}(18/\beta)^{(r+s)/2}.
\]
It depends on $\beta$. For $A=F_\beta/b_0$, the normalized second moment
on the left of \eqref{eq:heatrate} is
\begin{equation}
 \sum_{r,s}|A_{rs}|^2 r!s!(18/\beta)^{r+s}
       \frac{P_\beta(r,s)}{\pi_\beta(r,s)D_\beta(1)}.
 \label{eq:normcomp}
\end{equation}
The last fraction is bounded uniformly, and equals one at the origin.
It suffices to show that $A$ tends to the constant $H_{3\tau/2}(g_*)$
in the indicated norm. At any fixed polynomial, positive-degree terms
vanish in that norm. The constant term of a character is its value at
$g_*$. We have to justify removing the infinite tail.

Write $l=a+b$. The trace polynomials satisfy
\begin{equation}
  \|\chi_\lambda\|_{\beta,*}
        \le2\cdot3^l\max\{1,(18l/\beta)^{l/2}\}.
 \label{eq:normchar}
\end{equation}
This follows from the coefficient bound and $r+s\le l$.
At fixed label, Gaussian scaling about the identity gives
$\beta(1-r_\lambda)\to3 C_2(\lambda)/2$. Indeed $\sqrt\beta H$
for $g=\exp(\ii H)$ has limiting covariance three times the
identity in orthonormal coordinates under $h_\beta\dd g/b_0$.
The quadratic character term contributes half that covariance
times the Casimir. The expansion of $\sigma$ has a strict quadratic
minimum, so a Gaussian majorant controls the rescaled integral.
Thus the coefficient of $\chi_\lambda$ in
$A=\sum d_\lambda r_\lambda^{j_\beta+1}\chi_\lambda$ tends to the
heat coefficient, also when $\tau=\infty$.

For uniformity, first fix a sufficiently large $L_0$. If
$1\le l\le L_0\sqrt\beta$, then $1-r_\lambda\ge c_{L_0}l^2/\beta$.
To see this, integrate $1-\Ree\chi_\lambda/d_\lambda$ on
$\|H\|\le c/(L_0\sqrt\beta)$ only. In this ball every eigenvalue of
the Hermitian infinitesimal action of $H$ has modulus at most one,
since the representation occurs in a tensor product with $l$ factors.
Hence $1-\cos x\ge c' x^2$ applies. The normalized measure in the
ball dominates $c''\beta^4\dd H$. Integrating the quadratic form
there gives a constant times $C_2(\lambda)/\beta$, and
$C_2(\lambda)\ge l^2/2$. Consequently this range is dominated in
\eqref{eq:normchar} by a summable Gaussian in $l$ times an exponential
and a polynomial.

At larger $l$, integration by parts gives
$r_\lambda\le C\beta/l^2$. Indeed
$\int|\Delta h_\beta|\dd g\le C\beta b_0$, since $\Delta\sigma$
is bounded, $|\nabla\sigma|^2\le C\sigma$, and
$\int\sigma h_\beta\dd g=O(b_0/\beta)$. Choose $L_0$ to make this
bound at most $1/2$ above $L_0\sqrt\beta$.
Up to $\beta^{3/4}$, raising $1/2$ to $j_\beta$ beats the
$\exp(o(\beta))$ growth of \eqref{eq:normchar}. Between
$\beta^{3/4}$ and $B\beta$ for fixed $B$, the bound
$(C/\sqrt\beta)^{j_\beta}$ beats $\exp(O_B(\beta))$.
The dimensions and numbers of labels grow only polynomially.

Finally \eqref{eq:channel} and $d_\lambda m_{rs,\lambda}\le3^{r+s}$
give, for $l>B\beta$,
\[
 r_\lambda\le C\beta^4\Prob\{\operatorname{Pois}(\beta)\ge l\}
             \le C\beta^4(\ee\beta/l)^l .
\]
For $B>\ee^2$ and $\beta$ large this is at most
$\exp[-l\log(l/\beta)/3]$. Raising to $j_\beta$ gives a summable
vanishing tail even with \eqref{eq:normchar}. This proves the claimed
norm limit. For the fixed heat function, Gaussian decay in $l$ suffices
in all ranges, using $r_\lambda\le1$. Equation~\eqref{eq:normcomp}
completes the proof.\done
\section{What reaches the continuum}\label{sec:continuum}

The single cut was a deliberately restricted experiment. A local
continuum field is measured differently. For example, a calibrated
meson source specifies spin and color contractions as well as a position.
Two such sources a fixed physical distance apart are separated by a
growing number of lattice steps. Recording only the two counts on
one shrinking square would discard most of this information.

\subsection{External input and the comparison}

We use the precise massive six-flavor target in the source archive
of Ref.~\onlinecite{archive}. It is distinct from a pure Yang--Mills
existence claim. Our continuum result is relative to that construction.
The lattice results of Secs.~\ref{sec:finite}--\ref{sec:rates} make
no use of it.

Here are the parts of the input needed for the argument. For every
fixed tolerance $\epsilon>0$ and all sufficiently large reference
inverse couplings, the construction gives one sequence of Wilson
tori of spacing $a_i\to0$, growing physical side and bare inverse
coupling $\beta_i$. It supplies one calibration of polynomial
insertions for all field levels. Ordered correlations converge uniformly
on compact sets of distinct physical positions. The field space is
the union of finite-dimensional levels spanned by the images of the
labels at those levels. The target also provides the following
properties.

\begin{enumerate}
\item The limiting correlations $S$ are smooth off coincidences,
translation invariant, graded symmetric and reflection positive.
A nonzero field has a strictly positive reflected two-point function
at some positive separation. Time reflection includes the antilinear
field adjoint and reverses the word.
\item The ensemble decomposes as $S=\int S_y\dd\nu(y)$ on a compact
metrizable family with full support and continuous separated readings.
The same field labels apply to every member. The ensemble and members
obey bounds at fixed minimum separation and bounds for insertion of a
finite word strictly inside a time slab. We give their use below.
\item Almost every member and a designated member admit a cyclic,
positive-energy relativistic reconstruction, with a unique invariant
vacuum line. The ordered complex-time correlations have the
Euclidean restrictions and joint tempered real-time boundary values
of that reconstruction.
\end{enumerate}

These are the roles of the clauses \code{Fields.Scaling},
\code{Fields.Euclidean}, \code{Vacua.Decomposes} and
\code{Reconstruction.Theory} in the archived target. The fitted
mass parameters are part of its particular calibration. The separate
draft assessment\cite{scope} discusses open matching questions.
No identification with prescribed experimental quark masses is needed.

\begin{theorem}[Ordered observable comparison]\label{th:comparison}
For the sequence and calibration just described, one system of
signed marked surfaces gives every ordered separated Euclidean
correlation in the ensemble at fixed physical positions.
The ensemble readings determine the law of the distinct kernels $S_y$.
For any chosen kernel in its support and any finite list of tests,
one common reflected boundary preparation of the surfaces approximates
all those tests simultaneously to arbitrary accuracy, with the
preparation outside any prescribed bounded region. For every chosen
kernel admitting the stated reconstruction, the ordered real-time
distributions, smeared field products on their cyclic domain, and
joint translation spectral projections obtained from these data
are unitarily equivalent to those of that reconstruction.
\end{theorem}

The target supplies the running parameters, the calibration and
existence of the continuum theory. The observations consist of the full
marked sums and their limits. Theorem~\ref{th:comparison} neither
constructs a limit of individual sheet histories nor selects a
preferred vacuum when several are available.

For example, the right side of \eqref{eq:mark} determines exactly
which factorial of a count to use for a specified plaquette source.
A calibrated field can require a linear combination of many such
sources and additional open sides. Restricting to the one-square
experiment of Theorem~\ref{th:main} before passing to the limit
would throw away that information. We do not assume that a fixed
one-link projector itself has a nonzero continuum limit.

\subsection{The same sequence for both experiments}\label{sec:witness}

The slope condition in the target implies
$\beta_i/\log(1/a_i)\to b_*>0$ in its convention. The lattice
side $n_i$ is the product of an even physical side in reference units
and the integer inverse spacing. The latter is a product of successive
integer blocking ratios in a common scheme. Choose a fixed initial
product $L\ge2$. Then $n_i/L$ is eventually even, and
$\log(1+\beta_i)=O(n_i)$.

One extra fact is needed to apply the slice estimate to these tori.
The displayed final target alone does not impose $3<d_f\le5$.
We retain a sequence in the proof for which all six bare offsets
tend to zero. Here is the mechanism. In the archived construction
one can increase a lower bound on each stride before choosing the
runs. At a stage with lower level $j$ and supplied positive constant
$\kappa$, take the maximum of the original bound, $\lceil\kappa\rceil$
and $2^{j+4}$. The admissibility test is quantified over every
stride above the old bound. The proof with the larger bound keeps
its hypotheses. On the resulting sequence, with $N_i$ stages, the
mass estimates retained in the verification files give
\begin{align}
 m_{i,f}&=A_i+B_i(2f-5),\qquad f=0,\ldots,5,\nonumber\\
 |A_i|&\le \exp\big((\log\log s_i)^2\big)/s_i,\qquad
 s_i/2\le\beta_i\le 2s_i,\qquad
 0<B_i\le C\,256^{N_i}a_i .
 \label{eq:bare}
\end{align}
The stage levels tend to infinity because every fixed field level
eventually fits. The mean log stride tends to infinity by the
enlarged bound. Hence $N_i=o(\log(1/a_i))$ and both $A_i,B_i$
tend to zero. This argument concerns the bare diagonal entries.
The distinct fitted continuum masses are different quantities.

For precision about this use of an internal construction,
Appendix~\ref{app:source} locates the retained inequalities and
the proof that they apply to the same fields as the surface limit.
On that sequence, the single-projector second moment is
$a_i^{-b_*+o(1)}$. A nonconstant polynomial measurement of
Theorem~\ref{th:main} instead costs a power of $\log(1/a_i)$.
These are statements about a one-plaquette measurement at the
regulator scale.

\subsection{From marked surfaces to a field space}

We prove Theorem~\ref{th:comparison} in steps. At each lattice spacing,
write the calibrated insertions as the ordered polynomial sources in
Sec.~\ref{sec:finite}. Use the same tori, coupling and six bare masses
for all words. The normalized surface answers are exactly the
calibrated Wilson answers. In particular the uniform separated limit
passes to those answers without interchanging an infinite area sum
and a scaling limit.

There is also a version with finite rational data. Enumerate a spanning
list of labels at each level, rational separated positions and the
finite ordered words in these choices. Physical positions can be
rounded with error $O(a_i)$, as the volume grows. At step $i$ take
the first $i$ tests that fit, keeping every earlier test once its
points are separated and fit. The area series at that step can be
truncated and all fixed complex coefficients approximated by pairs
of dyadic rationals. A finite list involves only finitely many
polynomials after truncation. Since the vacuum denominator is nonzero,
the truncation and rounding can be chosen commonly to make each
ratio error less than $1/i$. Use the same rounded datum at every
occurrence. The link rule is rational. Thus one sequence of finite
tables suffices for all the specified limits. This proves existence
of such tables given the trajectory, with no rate for computing the
trajectory or taking its limit.

To see how a field is recognized, compare its answers to a basis of
test fields at one fixed positive distance. In the ensemble, put
\[
  \Gamma(u,v)=S\big((\Theta u)(0),v(e_4)\big) ,
\]
where $e_4$ is the unit time vector. The analogous diagonal at
separation $t$ is nonnegative, and its square at the midpoint of two
positive separations is bounded by the product of its endpoint
values. These statements follow by reflection positivity and
Cauchy--Schwarz. If the diagonal vanishes at $t$, it vanishes at
every distance above $t/2$ and hence, by iteration, everywhere.
Faithfulness therefore makes $\Gamma$ strictly positive definite
on the field space. Two labels define the same field precisely
when all these pairings agree. Taking their columns of pairings as
the fields gives a linear bijection, compatible with every finite
level. All ordered readings descend through it by the equality of
correlations. The known adjoint and parity on labels descend as well.

\subsection{Recovering the vacuum law}\label{sec:recoverphase}

A phase may have zero individual probability. Selecting a phase
cannot in general be done by looking for a single atom in the
unconditioned data. Instead take copies of a finite experiment and
separate them far in Euclidean time.

For a positive-time word $A$ let $\Theta A$ be its reflected adjoint.
In each phase complete the span of positive-time words in the
positive semidefinite form $S_y(\Theta A\,B)$, after removing null
vectors. Translation forward by $t\ge0$ defines a symmetric
contraction $U_t$. For the contraction property, the norm of the
translated vector is bounded in $t$ by the fixed-separation bound.
Its square is $\av{v,U_{2t}v}$ in the reflected pairing.
Cauchy--Schwarz and iteration give the claim, including on null
vectors. Smoothness gives strong continuity. An insertion $L_A$
places a fixed word in the interior of a slab of width $d$ and
shifts the old word forward by $d$. It is bounded by the slab
clause. Its adjoint is the reflected word in the same slab.

Two details are needed here. First, the slab bounds can be taken
uniform in the phase. To prove this let $q_y$ denote squared norm
and $q=\int q_y\dd\nu$. If $q(Lv)\le C q(v)$ on the common formal
span, the same bound holds for $L^*$ by adjunction. If a phase
violated the bound, continuity and full support would give a set
of positive measure on which $q_y(v)>\eta>0$ and
$q_y(Lv)>c\,q_y(v)$ for some $c>C$. A null input could not cause a
violation since $q_y(Lv)^2\le q_y(v)q_y(L^*Lv)$.
Apply $L,L^*,L,L^*,\ldots$ alternately to obtain $v_j$.
The same inequality makes successive ratios of $q_y(v_j)$
nondecreasing. Their integral would grow at least as a positive
constant times $c^j$, contradicting the ensemble bound
$C^j q(v)$.

Second, in each reconstructed vacuum $U_t$ converges strongly to the
vacuum projection. Appendix~\ref{app:boundary} verifies the connection
between the Euclidean forms and the given real-time theory.
Consequently if $A_1,\ldots,A_l$ are fixed blocks and $m$ is a common
gap between consecutive slabs, then
\begin{equation}
 \lim_{m\to\infty}\lim_{i\to\infty}
       \mathcal S_i(A_1,\ldots,A_l\,;m)
         =\int \prod_{j=1}^l S_y(A_j)\dd\nu(y).
 \label{eq:replicas}
\end{equation}
Here $\mathcal S_i$ is the unprepared normalized surface reading.
For each fixed $m$ the inner limit is already proved. In almost
every phase insert $U_m$ between bounded $L_{A_j}$ and take the
strong limit in this finite product. The common slab bounds justify
dominated convergence over phases. Reflected words give conjugate
coordinates. No uniform mixing time is assumed.

Use the real and imaginary parts of the countable separated readings
as coordinates. Their image $Y$ is compact and metrizable. It
distinguishes kernels, by smoothness and multilinearity. On this
image, \eqref{eq:replicas} determines all polynomial moments and
therefore the measure by uniform approximation. Equivalently, two
candidate compact images can first be put inside their compact union.
The measure has full support on $Y$, so the data recover $Y$ itself.
Only phases with identical kernels have been identified.

\subsection{One boundary preparation for many measurements}

Choose a point $y_*$ of $Y$ and a finite list of central words.
Their readings vary continuously on $Y$. Choose a neighborhood of
$y_*$ on which every reading varies by less than the desired tolerance.
A continuous function supported there and nonzero at $y_*$ has
positive squared integral. Approximate it uniformly by a polynomial
$p$ in the measured coordinates. The weighted mean
\begin{equation}
     \frac{\int |p(y)|^2 S_y(A)\dd\nu(y)}
          {\int |p(y)|^2\dd\nu(y)}
 \label{eq:filter}
\end{equation}
then approximates $S_{y_*}(A)$ for the entire list.

\begin{figure}[tb]
\centering
\includegraphics[width=.98\linewidth]{preparation.pdf}
\caption{A diagonal term of a boundary preparation. Two blocks in the future
and their reflected adjoints in the past surround a test $A$.
All the gaps $m$ can be taken equal. The denominator uses the
same placements with the central word replaced by the identity.}
\label{fig:preparation}
\end{figure}

Realize each monomial as a string of future blocks in
\eqref{eq:replicas}, inserting the identity in unused slots. Take the
linear combination with the coefficients of $p$ and its reflected
adjoint in the past, as in Fig.~\ref{fig:preparation}. Nonzero phase coordinates can be taken even by
parity, so placing them across the central word adds no fermion sign.
Cross terms pair different monomials of $p$ on opposite sides.
The common large-gap limit gives the numerator of \eqref{eq:filter}.
The empty central experiment, with the same gaps, gives the denominator.
First choose the polynomial, then finite gaps outside the prescribed
region, then a sufficiently fine regulator. Continuity of division at
the positive limiting denominator proves the simultaneous assertion.
A diagonal sequence exhausts the countable test list. In particular
this argument does not send the gap to infinity at fixed torus size.

A two-point example of the phase law illustrates the construction.
Suppose one real block has phase readings $+1$ and $-1$ with equal
probability. Its unprepared mean is zero, while the large-gap
two-copy reading is one. On this support $p(x)=(1+x)/2$ selects
the first phase, and the empty central experiment has limiting
value $1/2$. Every central word is then read in the first phase.
This example explains the need for the denominator. The argument
does not require the massive construction to have two phases.

\subsection{Real time and the operator domain}

Fix a recovered kernel with the stipulated reconstruction. At fixed
spatial positions, its values at strictly increasing imaginary times
determine the analytic functions on the ordered time domain. To see
this for a tuple $z$, vary a single complex parameter $w$ in
$w\Ree z+\ii\Imm z$. The allowed strip contains the real axis
and a segment of the imaginary axis about zero. The imaginary
segment lies in the known Euclidean data, so uniqueness gives the
value at $w=1$. The joint tempered boundary clause fixes the full
real-time distributions, including their values on tests meeting
coincidence sets.

Use these distributions to pair real-time words of smeared fields by
concatenating the adjoint-reversed left word with the right word.
Map a word to the corresponding operator product on the vacuum in
the given reconstruction. By the adjoint identity this map preserves
the entire Gram form. After quotienting null vectors and completing
it is unitary by cyclicity. Prefixing any smeared word now descends
to a single-valued operator on the word span, because its graph maps
to the graph of that operator on the cyclic domain. This holds for
every ordered product. Translating all test functions intertwines
the joint translation group and therefore all its spectral projections.
This proves Theorem~\ref{th:comparison}. The argument uses existence
of the ordered boundary values and of the reconstructed theory from
Ref.~\onlinecite{archive}. It does not derive them from reflection
positivity alone.
\section{Methods and verification}\label{sec:verification}

The finite arithmetic checks use explicit representations. Decomposing
tensor products by adding one fundamental or conjugate factor at a
time and expanding characters by \eqref{eq:schur} give inverse maps
in both orders for all 378 labels with $a+b\le26$. A separate program
computes the symbols for powers and products of $C_2,C_3$ by character
expansion. It checks the leading powers and coefficients of the
Poisson second moments, including the equal-degree pair $C_2^5,C_3^3$.

There is a direct numerical check on the constant in \eqref{eq:heatrate}.
At $\tau=\log 2$ the heat expansion at $g_*$ is a sum of
$d_{a,b}\chi_{a,b}(0,0)\,2^{-(a^2+ab+b^2+3a+3b)}$.
Through $a+b=15$, with the remaining absolute tail bounded by
$\sum_{l\ge16}(l+2)^4 2^{-3l-l(l-1)/2}$, its square lies between
$0.969144348148596361$ and $0.969144348148596362$.
This calculation uses only the limiting character series.

A small sign test uses one spatial site, two spin components,
three colors and four time layers. It compares a direct Wilson
determinant with the exterior-minor trace in Appendix~\ref{app:transfer}.
The calculations use both square roots of $-1$ modulo 1009 and
65\,537. All 24 comparisons agreed. Reversing the temporal seam changed
all 24 answers. These are finite checks of the sewing rule.

The formal calculation uses Lean 4.32.0. The independent Nanoda replay
checked 166\,921 declarations including the external dependencies.
The local kernel replay covered 26 modules, including five generated
adaptations. Appendix~\ref{app:source} describes the additional result
obtained from the archive. Other formal lemmas check the finite
character inversion given the basis change, uniqueness of the ordered
boundary and the isometry of Gram completions. Neither the analytic
estimates of Sec.~\ref{sec:rates} nor the complete vacuum preparation
argument are certified by that count.

OpenAI Codex (GPT-6, OpenAI) assisted with the mathematical analysis,
literature search, programs, formal proofs and figure code. It generated
most of the text.
It was used to trace the hypotheses through the archived proof, develop
the inversion and its error bounds, and test the formulas independently
with representation arithmetic and exterior minors. The computations
are deterministic. The accompanying files specify the inputs, algorithms
and scope of each check.

\section{Conclusion}

A count pair gives triality immediately. To recover the probability of
one electric representation, an exact rule must put large weight on
rare counts. For the Casimirs, fluctuations around typical counts
suffice and their cost is a power of the inverse coupling.
This distinction persists on the particular sequence used here.

The gauge--string comparison proved here has a precise scope.
At each finite cutoff one can remove the link variables and use
the marked worldsheet sum, including the transfer operator on the
cut. In the continuum, the equality is between the observable
theories generated by the calibrated local sources in a chosen
vacuum. It includes their ordered products and time translations.

The scale sequence still comes from the gauge theory. We have no
probability law on individual continuum surfaces, and the argument
does not identify a smooth fundamental string theory. Deriving the
running parameters independently on the string side remains open.

\section*{Acknowledgments}
The computational and drafting assistance is described in
Sec.~\ref{sec:verification}. This work received no external funding.

\section*{Author declarations}
\subsection*{Conflict of interest}
The author has no conflicts of interest to disclose.
\subsection*{Ethics approval}
This theoretical study involves no human participants or animals.
\subsection*{Author contributions}
\textbf{Luka Buttigan} (conceptualization) proposed the research direction and defined
the problem of comparing the arithmetic surfaces with the ordered
observables of the massive construction. He reviewed the whole manuscript
and checked and understood parts of the arguments in detail.

\section*{Data availability}
The upstream proof is available from Ref.~\onlinecite{archive}.
The example in Table~\ref{tab:examples} is specified by
Eqs.~\eqref{eq:schur} and~\eqref{eq:exactcost}.
The local programs, Lean proofs and verification logs are available
on Zenodo,\cite{software} version 1.0.0,
\href{https://doi.org/10.5281/zenodo.25431249}{10.5281/zenodo.25431249}.
\section*{Preprint license}
Copyright 2026 Luka Buttigan. This article is distributed under a
\href{https://creativecommons.org/licenses/by-nc-nd/4.0/}{Creative Commons
Attribution-NonCommercial-NoDerivatives 4.0 International
(CC BY-NC-ND) License}.

\appendix
\section{Sewing across time with six unequal masses}\label{app:transfer}

The transfer argument has two uses. Even powers of a self-adjoint
operator suffice for the count law. A positive operator on a spatial
slice gives the extra estimate needed for the noise bounds. We keep
these steps separate. For background on transfer matrices and reflection
positivity with lattice fermions see
Refs.~\onlinecite{Luscher:1976ms,Osterwalder:1977pc,Creutz:1999zy}.

\subsection{The time seam and the trace}

Choose one direction as time and diagonalize its Dirac matrix, ordering
the two eigenspaces as $(-,+)$. At one slice write the Grassmann variables
as two lists
\[
             a=(\bar\psi_-,\psi_+),\qquad b=(\psi_-,-\bar\psi_+).
\]
Within this appendix $a,b$ are the Grassmann lists.
Each $b_i a_i$ equals the original paired volume factor at that index.
Let $V$ denote the spatial links at the slice and $g$ a list of time
links. On the two parts of the lists let $R(g)$ act by $g$ and $\bar g$,
respectively, with the site, spin and flavor repetitions understood.
The time coupling in the exponent is
$s_j a_j^{\mathsf T}R(g_j)b_{j+1}$, with $s_j=-1$ only across the
last seam. For ordered subsets $I,J$ write $a_I$ in increasing order
and $b_J^{\rm rev}$ in decreasing order. Expansion gives
\begin{equation}
 \exp(s_j a_j^{\mathsf T}R b_{j+1})=
    \sum_{|I|=|J|}s_j^{|I|}\det R_{I,J}\,
                  a_{j,I}\,b_{j+1,J}^{\rm rev}.
 \label{eq:timebond}
\end{equation}
Reversal of the $b$ list absorbs the sign from sorting the pairs.
The minors are the matrix of the exterior representation $\rho(g)$.

Let $D_s(V)$ omit the time hops but retain the full diagonal in
\eqref{eq:dirac}. If $\mathcal B$ extracts the paired top coefficient
on a slice, set
\begin{equation}
       Q(V)_{JI}=\mathcal B\big(b_J^{\rm rev}a_I
                           \exp(-\bar\psi D_s(V)\psi)\big).
 \label{eq:slice}
\end{equation}
To close the time direction, the final $b$ list must pass all the
preceding time letters. Their total number together with that list
is even. This reordering contributes $(-1)^{|J_0|}$, which cancels
the antiperiodic sign on the seam since $|I_{n-1}|=|J_0|$.
The unmarked spin contraction is therefore the ordinary trace
$\Tr\prod_{j=0}^{n-1}Q(V_j)\rho(g_j)$ in time order.
All statements about ordered odd sources use the original ordering
in Sec.~\ref{sec:finite}.

\subsection{Positivity on a spatial slice}

In the chosen basis the spatial matrix has block form
\[
    D_s=\begin{pmatrix} C & S \\ -S^\dagger & C\end{pmatrix},\qquad
    C_f=d_f I-\sum_{\mu\ne{\rm time}}(L_\mu+L_\mu^\dagger)/2
\]
with identity on the corresponding spin multiplicities.
Exchange $a,b$ antilinearly and reverse the order of factors, writing
this adjoint as a star. The exponent in \eqref{eq:slice} becomes
\[
     b^{\mathsf T}\operatorname{diag}(C^{\mathsf T},C)a
                     +F(a)+F(a)^*,\qquad
     F(a)=-a_-^{\mathsf T}S a_+ .
\]
This fixes the paired volume under the star, so $Q$ is Hermitian.
It also exhibits a positive Gram form when all $d_f>3$. Each of the
three Hermitian shift averages has norm at most one, so $C>0$.
Absorb $\exp(F)$ into the polynomial in $a$ and its adjoint into the
left factor. Diagonalize the positive middle matrix by conjugate
unitary changes of the two lists. A monomial now has squared norm
equal to the product of the eigenvalues on the unused slots,
and distinct monomials are orthogonal. This proves positivity.

Under the rotation $V^g_{xy}=g_xV_{xy}g_y^{-1}$ the lists $b,a$
transform by $R(g),\overline{R(g)}$. Hence
$Q(V^g)=\rho(g)Q(V)\rho(g)^\dagger$.
The full exterior index is invariant, since the determinant of
$R(g)$ is one, and its diagonal entry in $Q$ is one.

\subsection{The projected time operator}

On spatial Haar $L^2$ with values in the exterior index space define
$A$ as multiplication by $Q(V)$ times the spatial plaquette weights.
Define the scalar convolution $B_0$ and the orthogonal projection
$\Pi$ by
\begin{equation}
 B_0(V,W)=\prod_e h_\beta(W_e V_e^\dagger),\qquad
 (\Pi u)(W)=\int\rho(g)u(W^{g^{-1}})\dd g .
 \label{eq:transfer}
\end{equation}
A time plaquette contains $(V')^g_e V_e^\dagger$, so the integrated
kernel is $B=(B_0\otimes I)\Pi$. Both $A$ and $B_0\otimes I$
commute with $\Pi$. The character expansion in \eqref{eq:channel}
makes $B_0$ positive and trace class. On one link its multipliers
are $b_\lambda$ on the conjugate matrix coefficients, with
$\sum d_\lambda^2 b_\lambda=h_\beta(1)=1$.
Each corresponding representation projection commutes with the
gauge action. Replacing a plaquette as in Sec.~\ref{sec:positive}
therefore acts by the stated scalar on each block.

The cyclic integral of \eqref{eq:timebond} now gives
\[
               Z=\Tr T^n,\qquad T=B^{1/2}A B^{1/2}.
\]
All spatial multipliers are bounded at fixed volume. The formula can
also be obtained by finite character truncations converging in trace norm.
Compression to the full exterior index commutes with $B$ and removes
the fermionic factor of $A$. The compressed operator is the pure gauge
transfer on the invariant subspace. By contraction of the Schatten
$n$-norm under compression and evenness of $n$,
\begin{equation}
            Z=\|T\|_n^n\ge Z_{\rm pure}>0.
 \label{eq:compression}
\end{equation}
This holds for all real diagonals. Finally, if $A\ge0$, shift the
square roots to the spatial factor. A nonnegative spatial observable
$M$ on one slice commutes with $A$ and has unnormalized integral
$\Tr[M(A^{1/2}BA^{1/2})^n]\ge0$. This establishes the positive marginal
used in \eqref{eq:price}, including for a whole elementary cube.
\section{A uniform bound for deleting a face}\label{app:estimate}

The ratio $1/h_\beta$ can be very large on rare configurations.
To justify its use we exploit the other five sides of an elementary
cube. We first give the estimate that lets us change a fixed patch
of action without paying a cost proportional to the volume.

\subsection{Pressure comparison}

All constants in this appendix are independent of $n,\beta$ and
the diagonals in the range of Proposition~\ref{prop:comparison}.
Use the normalization in \eqref{eq:h}. At $\beta\ge1$ the pure
gauge partition obeys
\begin{equation}
 \exp(-CV)\beta^{-12V-4}\le Z_{\rm pure}(\beta)
               \le\exp(CV)\beta^{-12V+12n^3}.
 \label{eq:pressure}
\end{equation}
For the lower bound fix a spanning tree to the identity by changes of
site frames. The remaining $3V+1$ links have independent Haar measure
before insertion of the action. Restrict each to a ball of radius
$c/\sqrt\beta$ about the identity. Its measure is bounded below by
$c'\beta^{-4}$. The triangle inequality gives $\beta\sigma(U_p)=O(1)$
there for every face. For the upper bound drop all spatial faces and
the last layer of temporal faces. At fixed time links the remaining
integrals are $3n^3$ open chains of length $n-1$, each contributing
$b_0^{n-1}$. The bound $b_0\le C\beta^{-4}$ proves \eqref{eq:pressure}.
In particular, for fixed $0<\alpha<1$,
\begin{equation}
       Z_{\rm pure}((1-\alpha)\beta)/Z_{\rm pure}(\beta)
                  \le \exp(C_\alpha V)
\end{equation}
because $\log(1+\beta)=O(n)$.

\subsection{Replicating a cube}

We use a reflection argument of the chessboard type.\cite{Biskup_2009}
For a scalar gauge-invariant observable supported strictly in a
half-torus, reflection through the two bounding bond planes followed
by conjugation gives a positive pairing between the two halves.
Here this fact follows directly from Appendix~\ref{app:transfer}.
Use the normal to the planes as time, with the negative seam on a
boundary. In each half the internal time bonds form open chains.
Gauge transformations within each half set their matrices to the
identity, leaving gauge averaging on the two cuts. The observable
becomes a function of the ordered spatial layers in the half.
For a product of functions of single layers, insert these scalar
multipliers beside the factors $A$ in the half product, with
$B_0\otimes I$ between them and $B^{1/2}$ at the two ends.
Reflection reverses the order and gives the adjoint half product.
The full pairing is the Hilbert--Schmidt inner product. Finite sums
of products approximate continuous functions of the layers uniformly.
The two boundary kernels are Hilbert--Schmidt, so the trace identity
passes to the limit. Equivalently, one can take the uniform limit
directly in the finite Haar integral. This derivation uses the
cancellation of the two seam signs in \eqref{eq:timebond}.

Tile the torus by blocks of side $L$. In each occupied block insert
one factor
$\exp(\alpha\beta\sum_{q\subset C}\sigma(U_q))$
on an elementary three-dimensional cube $C$ whose vertices lie in
that block. Blocks in a full pattern have disjoint faces. After
insertion every face has at least $(1-\alpha)\beta$ of its original
inverse coupling left. Each projected shift in \eqref{eq:dirac}
is unitary, so $\|D_f\|\le d_f+4\le9$. Taking absolute values
of the six determinants bounds the full-pattern numerator by
$9^{72V} Z_{\rm pure}((1-\alpha)\beta)$.
Use \eqref{eq:compression} and \eqref{eq:pressure} to bound the
normalized absolute value by $\exp(C_\alpha V)$.

Here is the step that converts the volume bound into a local bound.
Let $F(I)$ be the largest absolute normalized value for the occupied
set of blocks $I$, maximizing over the allowed cube positions.
At a bond-plane cut along block boundaries let $I_+,I_-$ be obtained
by copying each half onto the other by reflection. Then
\[
  F(I)^2\le F(I_+)F(I_-),\qquad |I_+|+|I_-|=2|I|.
\]
If $F(I)\exp(-C_\alpha L^4 |I|)$ had maximum greater than one,
a maximizing pattern would be nonempty and both copies would be
maximizers at every cut. Start with one occupied block. Repeatedly
reflect a run of occupied blocks about its end, retaining the run,
until it fills a line. Once it contains half a line, copy that half.
Repeat with lines, planes and layers to obtain a full maximizing
pattern, contradicting the full-pattern bound. Only evenness of
$n/L$ is needed. The single-cube expectation is therefore bounded
by $\exp(C_\alpha L^4)$. A translation of the tiling allows any
prescribed cube.

\subsection{Recovering more than the entire face weight}

Choose an elementary cube containing the measured plaquette $p$
and take the remaining axis as time. In the resulting positive
spatial marginal, all six faces can be compared pointwise.
Transport the face holonomies to one vertex of the cube. With a
suitable ordering and orientations their product is the identity,
by cancellation of the links. The distance $\|g-I\|_{\rm HS}$ is
unchanged by conjugation and inversion and is subadditive under
multiplication. Squaring the triangle inequality gives
\[
 \sigma(U_p)\le5\sum_{q\subset C,\,q\ne p}\sigma(U_q),\qquad
 \sigma(U_p)\le\frac{5}{6}\sum_{q\subset C}\sigma(U_q).
\]
Choose any $0<\epsilon<1/5$ and
$\alpha=5(1+\epsilon)/6<1$. The preceding cube estimate proves
\eqref{eq:price}. Positivity was used for this last comparison on a
slice. None of the preceding steps treats the product of six
unequal Wilson determinants as a pointwise positive density.
\section{The vacuum projection in the reflected pairing}\label{app:boundary}

Here we justify the identification used in \eqref{eq:replicas}.
The point is that uniqueness of an invariant vector in the relativistic
theory must apply to the particular Euclidean word vectors used in the
preparation. We recall the argument with the ordered boundary condition
of our input. General accounts of Euclidean reconstruction and the
Wightman formulation are given in
Refs.~\onlinecite{Osterwalder:1974tc,Streater_2001}.

Use a reconstructed phase and write the real-time vacuum distributions
in successive position differences. Translation invariance removes the
common position. The Fourier variable at each cut has support in the
closed forward cone, in the convention in which a positive imaginary
time gap $d$ gives $\ee^{-d p_4}$. Indeed, translating the suffix of a
word of smeared fields relative to its prefix gives a matrix coefficient
of the translation group between the adjoint prefix and the suffix.
A Schwartz average of that translation with Fourier support off the
cone gives zero. Density of sums of product tests in joint Schwartz
space and the invertible change to differences give the stated support
in each variable.

At positive imaginary gaps the resulting Fourier--Laplace transform
is well defined. Each damping factor has a Schwartz extension from
a neighborhood of the cone. Outside a ball multiply by a smooth cutoff
which is one near the cone and vanishes unless $p_4>|\mathbf p|/2$.
Use one on a smaller ball. Derivatives of the damped factors have
polynomial bounds uniform for gaps decreasing to zero on this support.
Testing against Schwartz functions therefore gives the original
tempered boundary. This transform agrees with the prescribed
continuation. To verify uniqueness from the boundary, subtract the
two continuations, smear in all real variables with a compact smooth
test and vary the complex times by $w e$, where $e$ is a fixed list
of strictly increasing real heights. This gives a holomorphic function
for $\Imm w>0$ with continuous zero boundary. The continuity follows
from the joint distributional limit and the continuity of translations
of the test, using uniform boundedness on compact test supports.
Schwarz reflection and uniqueness give zero. This argument for each
test and height list gives equality in the interior by continuity.

For a positive-time word with strictly increasing times, use a joint
wave packet in the corresponding real-time increments, starting at
the reflection plane. Its Fourier factors near the cones are
$\exp(\ii\mathbf p\cdot\Delta\mathbf x-dp_4)$, with the extensions
just described. Finite sums of product tests converge to this packet
in Schwartz space. The resulting vectors converge in Hilbert norm,
since their squared differences are controlled by the doubled vacuum
distribution evaluated on the corresponding pair of tests. In the
inner product the first two damping factors adjacent to the reflection
plane multiply at the common cut momentum, so their times add.
Reversal and conjugation give precisely the reflected left block.
Inserting an additional gap $t$ gives the identity
\begin{equation}
      S_y(\Theta A\,U_tB)=
          \langle v_A,\ee^{-tH_y}v_B\rangle .
\end{equation}
It holds first at strictly ordered times. Graded permutation and
continuity in the reflected norm cover coincident heights at distinct
spatial positions. The empty vector maps to the vacuum. These inner
products give an isometry of the reflected space into the reconstructed
space. No identification of unbounded point fields at equal locations
is needed.

Zero energy implies zero spatial momentum by the cone condition.
Vacuum uniqueness gives strong convergence of $\ee^{-tH_y}$ to the
vacuum projection. Applying the displayed identity to the norm of
$U_t(A-S_y(A)\one)$ proves the required strong convergence on reflected
words and then, by contractivity, on their completion.

\section{Which part of the archived proof is used?}\label{app:source}

All file paths in this appendix are relative to \code{proof/YM} in
revision \code{53f81ca} of Ref.~\onlinecite{archive}. The declaration
\code{Massive.Goal} in \code{Massive/Target/Statement.lean} quantifies
the tolerance before the reference inverse coupling. We keep that
order. The finite system and the bare running variables occur in
\code{Massive/Finite/Core.lean} and \code{Massive/Target/Tower.lean}.
The pointwise normalizations and the polynomial sources are those in
\code{Massive/Target/Calibration.lean}. No per-experiment fit enters
the surface expansion.

For the additional conclusion \eqref{eq:bare}, the retained argument
in \code{Mistral/Orchid.lean} increases the lower stride bound in
the existence statement for the runs. In the notation of the supplied
Lean modules, the proof of \code{tracked} uses
\code{VStages/FullRun.lean}. The offset estimate follows from the
terminal mass window after the lower bound on the stride absorbs its
constant $\kappa$. For the splitting, the six directions are
$2f-5$ with $f=0,\ldots,5$. The intermediate positive amplitudes
satisfy $L_j c_{j+1}/256\le c_j$, $c_N\ge1$ and $p c_0=x_*>0$
with $x_*$ fixed along a run family. The split coefficient is at most
$p$. Multiplication gives $B_i\le x_*256^{N_i}a_i$.

The generator \code{retain.py} verifies the input digests before
replaying the five affected arguments. It transports the bounds
through \code{Mistral/Aster}, \code{Sunda/Vermil}, \code{Kly/Viceroy}
and the final step in \code{Plata/Massive}. On a subsequence the
mass estimates are simply restricted to its indices. The generated
declaration \code{YM.Massive.six\_with\_surfaces} retains the original
conclusions, the vanishing bare masses, the divergence of the bare
inverse coupling, and a single family of surface sums with ordered
separated convergence. Projecting it to the original target is also
checked. The formal surface representation uses finite lists of
incidences with weights and a series in the total area. Its comparison
is at the level of marked integrands. The drawing of a history as
joined sheets, the one-cut law and the stability theorems are
mathematical arguments in this article.
\bibliographystyle{aipnum4-2}
\bibliography{sources}
\end{document}